\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\st}[2]{#1[#2]}
\newcommand{\bin}[2]{\binom{#1}{#2}}
\title{The covering number \(C(14,7,4)\) is 44}
\author{Eric Dwares}
\date{23 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove that the minimum number of seven-element blocks covering all quadruples on fourteen points is 44. At most six points in such a covering lie in exactly 21 blocks each. A covering with 45 blocks attains this degree bound. The computer-assisted proof classifies all triple coverings on thirteen points by 21 six-sets into 46,295 isomorphism classes and excludes seven simultaneous links by comparing their common blocks. The result implies \(C(15,8,5)\ge83\).
\end{abstract}

\section{The degree obstruction}

Write \(C(v,k,t)\) for the minimum number of \(k\)-subsets of a \(v\)-set needed to contain every \(t\)-subset. A block is also called a row. We allow repetitions throughout the lower bound. For a family \(\B\) let \(\st{\B}{x}\) denote the multiset of rows containing \(x\), and let its \emph{link} at \(x\) be the result of deleting \(x\) from each of these rows. Write \(d_x,d_{xy}\) for the numbers of rows containing a point or a pair.

\begin{theorem}\label{thm}
\(C(14,7,4)=44\).
\end{theorem}

Little \cite{little}, with AI collaboration credited to Solly, proved \(C(13,6,3)=21\). Two successive applications of the Sch\"onheim bound \cite{sch} give lower bounds of 42 for \(C(14,7,4)\) and 79 for \(C(15,8,5)\). Gordon, Kuperberg and Patashnik \cite[Table~4]{gkp} recorded a covering with 44 blocks. We exclude both 42 and 43 blocks.

A point link of a quadruple covering on fourteen points is a triple covering on thirteen points. Thus every point has degree at least 21. If \(m\) points have degree 21 and the covering has \(b\) blocks, then
\[
       7b\ \ge\ 21m+22(14-m)=308-m .
\]
Consequently \(b\le43\) forces \(m\ge7\). We prove the following sharp restriction, regardless of the number of blocks.

\begin{proposition}\label{six}
In a covering of the quadruples on fourteen points by seven-sets, at most six points have degree 21.
\end{proposition}

The proof uses two exhaustive computations. First we list all possible links at degree 21. Then we test whether seven such links can prescribe the same rows wherever they overlap. The second computation uses no assumption about the number of rows avoiding the seven points. After proving the obstruction, we give an example attaining it.

\section{Classifying the possible links}

The use of a common restriction to join derived designs appears in the work of \"Osterg{\aa}rd and Pottonen \cite[Section~2]{op}. Gippini Requeijo \cite[Section~3]{gippini} gives a general reduction using a point of minimum degree. For a related obstruction using three such points, see \cite[Proposition~3]{triple}. Little \cite[Sections 3--5]{little} selects two points of degree nine meeting four or five times for the twenty-row problem, identifies isomorphic residual hypergraphs and applies integer dual bounds. Here we classify all solutions with 21 rows. Four prescribed links leave only nine points for the last rows, even when all the prescribed pairs meet just three times.

\begin{lemma}\label{pair}
No eight five-sets cover the pairs on twelve points. There are 107 isomorphism classes of coverings with nine five-sets.
\end{lemma}
\begin{proof}
We give the regeneration of these known counts \cite{little}. Every point has degree at least three, since it has eleven partners. Both sizes have a point of degree three by averaging. Its three traces of size four cover the eleven remaining labels with a single excess incidence. Up to relabelling they are
\[
       pA,\quad pB,\quad D,\qquad |A|=|B|=3,\quad |D|=4,
\]
where \(p,A,B,D\) partition the labels and juxtaposition means union.

More generally fix the traces \(K\) of any prescribed point. Construct \(h\) more five-sets on the eleven labels. Assign to each label \(i\) a support \(S_i\subseteq\{1,\ldots,h\}\) listing the new rows that contain it. Use all subsets, subject to
\[
 |S_i|\ge \max(0,3-d_i(K)),\qquad
 S_i\cap S_j\ne\varnothing\ \text{if no member of }K\text{ contains }i,j .
\]
Each row index must occur five times. These conditions suffice, since \(K\) already covers the eleven labels. Process columns in fixed order. Among rows with identical prefixes, put the ones before the zeros in the new column. Sorting rows in this way preserves every multiset. Different labels may have identical supports.

Reject a full row receiving another entry, or an unfilled row when fewer labels remain than its vacancies. Reserve the remaining column minima. For each assigned column, the vacancies in its rows must accommodate every unassigned partner missed by \(K\). These checks discard no completion. For the three displayed traces, the labelled counts are zero for \(h=5\) and 170,208 for \(h=6\). Restoring the prescribed point and identifying isomorphic families, allowing this point to move, gives 107 classes.
\end{proof}

\begin{lemma}\label{catalog}
There are 46,295 isomorphism classes of coverings of the triples on thirteen points by 21 six-sets. All have distinct rows.
\end{lemma}
\begin{proof}
Every point link covers pairs, so every degree is at least nine by Lemma~\ref{pair}. The excess \(21\cdot6-13\cdot9=9\) leaves at least four points of degree nine. Choose four such points. Call one \(a\) and the others \(x,y,z\), choosing \(a\) to maximize the sum of its three pair multiplicities within the four.

Fix the link at \(a\) in one of the 107 forms. Its rows specify all rows through \(a\). For each \(u\in\{x,y,z\}\), delete \(a,u\) from the rows through both. These \(d_{au}\) four-sets form \(K\) in the construction of Lemma~\ref{pair}. Generate all \(9-d_{au}\) private five-sets in the link at \(u\) avoiding \(a\), then restore \(u\) to them. Denote this latter family of six-sets by \(P_u\). Only the first link was fixed up to isomorphism. The other three lists contain \emph{all} labelled choices. A cached list for an isomorphic \(K\) may be transported by any one isomorphism, since the inverse transports every solution back.

Try every triple of other marks among the twelve. For each \(u\), writing \(v,w\) for the other two, retain only
\[
                d_{uv}+d_{uw}\le d_{av}+d_{aw}.
\]
Both terms on the left are known from the link at \(u\). This is the maximality condition at \(a\) after cancelling \(d_{au}\). The three choices must satisfy
\begin{equation}\label{join}
                 \st{P_u}{v}=\st{P_v}{u}
           \quad\text{for all three unordered pairs }u,v .
\end{equation}
Indeed, each side lists exactly the rows through both avoiding \(a\). Group each list by its two sorted restrictions. Matching on the three equalities and taking every product within matching groups enumerates exactly the compatible choices.

Take the nine rows at \(a\), all of \(P_x\), the rows of \(P_y\) avoiding \(x\), and those of \(P_z\) avoiding \(x,y\). This counts every required occurrence once, even for rows meeting three marks. Discard totals greater than 21. Let \(f\) be the number of rows left. These must be six-sets of the nine unmarked points. Only triples on these nine points need checking. The numbers of compatible choices before the last search are
\[
\begin{array}{c|rrrrrr}
 f&0&1&2&3&4&5\\ \hline
 \text{choices}&2\,068\,216\,365&136\,511\,463&6\,569\,044&124\,766&28\,716&13
\end{array}
\]
No other \(f\) occurs. If more than \(20f\) triples remain, discard the choice. Otherwise, for any uncovered triple try each of the \(\bin63=20\) possible rows through it and recurse. One such row must occur in any completion and can be taken next. The checker stops with an error if coverage is achieved with unused rows. This never occurs.

Each completed family maps by an explicit point bijection to a listed representative. Conversely every representative occurs, covers all 286 triples and has 21 distinct rows. Pairwise isomorphism checks give the following counts by number \(\ell\) of degree-nine points.
\[
\begin{array}{c|rrrrr}
 \ell&4&5&6&7&8\\ \hline
 \text{classes}&24\,855&19\,655&1\,623&150&12
\end{array}
\]
The initial choice of a maximizing point and the full labelled lists show that every covering occurs up to a permutation.
\end{proof}

Lemma~\ref{catalog} also recovers the lower bound of 21 without using Little's result. A smaller triple covering could be padded to 21 by repeating a row. This would contradict the distinctness assertion of the lemma.

\section{Six neighbours of a centre}

\begin{proof}[Proof of Proposition~\ref{six}]
Suppose \(c\) and six other points have degree 21. Identify the link at \(c\) with a representative \(\A\) from Lemma~\ref{catalog}, on a label set \(V\) of size thirteen. For any \(y\in V\), put
\[
    K_y=\{R\setminus\{y\}:R\in\st{\A}{y}\}.
\]
If \(y\) has degree 21, its link must be a representative \(\B\) with one mark \(b\) corresponding to \(c\). The link of \(\B\) at \(b\) must map onto \(K_y\). Try all such \((\B,b)\) and all bijections \(\pi\) of the remaining labels onto \(V\setminus\{y\}\) giving this equality. Store the possibilities
\[
      P_y=\big\{\{y\}\cup\pi(R):R\in\B,\ b\notin R\big\}.
\]
Every row of the covering through \(c,y\) is accounted for in \(K_y\). Conversely a proposed link at \(y\) prescribes \emph{all} remaining rows at \(y\). In particular, keeping only one image of its private rows under the automorphisms of \(K_y\) could lose a compatible solution.

The rows in \(P_y\) are the full seven-sets through \(y\) that avoid \(c\). Grouping by the isomorphism type of \(K_y\) gives the following table. Each type is counted once. For each we fix a labelling and count the distinct private families in it. The last column gives the sum of these counts.
\[
\begin{array}{c|r|r}
 |K_y|&\text{types}&\text{private families}\\ \hline
9&107&1\,000\,348\\
10&31\,434&621\,464\\
11&14\,717&26\,092\\
12&36&38
\end{array}
\]
Transport the entire list back to the actual labels of each mark. As in \eqref{join}, for any two chosen marks the rows through both must agree exactly. This gives the following finite test.
\begin{enumerate}
\item Order the thirteen marks by increasing list size, breaking ties by decreasing label. The earliest of six selected marks is among the first eight. Try each possibility \(y\) and each \(P_y\) in its list.
\item For each later mark \(z\), retain all candidates \(P_z\) with
\(\st{P_z}{y}=\st{P_y}{z}\). At least five different marks must retain candidates.
\item Order the remaining marks by increasing surviving list size. For the counts below, break ties by taking the later mark in the order of step~1 first. Choose five distinct marks in this new order, one candidate each. Try each possible next mark leaving enough later marks, and require equality of the common rows with every previously chosen candidate.
\end{enumerate}
There are \(91\,473\,167\) initial choices. Only \(60\,190\) retain five or more marks. Summing the number of nonempty later lists over these retained choices gives \(305\,494\). The numbers of partial selections after adjoining \(0,1,2,3,4,5\) further marks in step 3 are respectively
\[
               60\,190,\quad111\,669,\quad10\,192,\quad4,\quad0,\quad0 .
\]
In a covering the earliest selected mark would survive step~2 with at least its five prescribed partners. In step~3 these five marks could be taken in the order of their surviving lists. Equality of the actual rows would hold at every comparison, so this branch would reach depth five. The final zero rules this out.
\end{proof}

\section{Conclusion and checks}

\begin{proof}[Proof of Theorem~\ref{thm}]
Proposition~\ref{six} gives \(7b\ge302\), hence \(b\ge44\). For completeness, the known upper witness from \cite{tables} is given below, with \(A,\ldots,E\) denoting \(10,\ldots,14\).
\begin{center}
\begin{tabular}{llll}
\texttt{123457A}&\texttt{123589B}&\texttt{123679C}&\texttt{1237BDE}\\
\texttt{12468BD}&\texttt{1249ACE}&\texttt{1249CDE}&\texttt{12568AE}\\
\texttt{125ABCD}&\texttt{126789C}&\texttt{134569D}&\texttt{13458CE}\\
\texttt{1348BCE}&\texttt{1368ACD}&\texttt{1369ABE}&\texttt{1378ACD}\\
\texttt{14567BC}&\texttt{1467ADE}&\texttt{14789AB}&\texttt{1567BCE}\\
\texttt{15789DE}&\texttt{159ABCD}&\texttt{234678E}&\texttt{2346ABC}\\
\texttt{23489AD}&\texttt{2356CDE}&\texttt{23589BC}&\texttt{2389ADE}\\
\texttt{24569BE}&\texttt{24578CD}&\texttt{24579BE}&\texttt{25679AD}\\
\texttt{2679ABD}&\texttt{278ABCE}&\texttt{345ABDE}&\texttt{346789E}\\
\texttt{3479BCD}&\texttt{35678AB}&\texttt{35678BD}&\texttt{3579ACE}\\
\texttt{45689AC}&\texttt{458ABDE}&\texttt{467ACDE}&\texttt{689BCDE}
\end{tabular}
\end{center}
Counting the four-subsets of each row gives \(560,364,56,21\) distinct quadruples of multiplicities \(1,2,3,4\), respectively. These exhaust the \(\bin{14}4=1001\) quadruples.
\end{proof}

\begin{corollary}
\(C(15,8,5)\ge83\).
\end{corollary}
\begin{proof}
In a covering of the five-sets on fifteen points by eight-sets, every point link has at least 44 rows. Point counting gives \(\lceil15\cdot44/8\rceil=83\).
\end{proof}

\paragraph{Sharpness of the degree bound.}
In the same notation, the following 45 blocks cover all quadruples and attain the bound of Proposition~\ref{six}.
\begin{center}
\begin{tabular}{lllll}
\texttt{1346789}&\texttt{2346789}&\texttt{12345AB}&\texttt{45789AB}&\texttt{56789AB}\\
\texttt{123458C}&\texttt{12369AC}&\texttt{12469AC}&\texttt{34789AC}&\texttt{12347BC}\\
\texttt{12578BC}&\texttt{34569BC}&\texttt{123459D}&\texttt{12347AD}&\texttt{34568AD}\\
\texttt{12579AD}&\texttt{12368BD}&\texttt{12468BD}&\texttt{34789BD}&\texttt{34567CD}\\
\texttt{12589CD}&\texttt{167ABCD}&\texttt{267ABCD}&\texttt{389ABCD}&\texttt{123567E}\\
\texttt{124567E}&\texttt{345789E}&\texttt{12348AE}&\texttt{12349BE}&\texttt{3467ABE}\\
\texttt{1289ABE}&\texttt{1568ACE}&\texttt{2568ACE}&\texttt{3579ACE}&\texttt{3468BCE}\\
\texttt{1279BCE}&\texttt{1278ADE}&\texttt{3469ADE}&\texttt{3578BDE}&\texttt{1569BDE}\\
\texttt{2569BDE}&\texttt{1234CDE}&\texttt{4789CDE}&\texttt{6789CDE}&\texttt{45ABCDE}
\end{tabular}
\end{center}
The degrees in label order are
\[
 24,24,25,25,21,22,23,23,23,21,21,21,21,21.
\]
The numbers of quadruples of multiplicities one through eight are
\(642,219,76,58,4,0,1,1\), respectively. Thus all 1,001 quadruples occur, and precisely \(5,A,B,C,D,E\) have degree 21. The example establishes sharpness over all coverings, without requiring a minimum number of blocks.

\paragraph{A shorter obstruction at 42.}
For exactly 42 rows every point has degree 21. For each centre link the supplement specifies two labels \(y,z\) for which the possible lists of common rows are disjoint. To check a record, generate the candidates at \(y\) and \(z\) as above and intersect the two sets
\[
    \big\{P_y[z]:P_y\text{ is a candidate at }y\big\}
    \quad\text{and}\quad
    \big\{P_z[y]:P_z\text{ is a candidate at }z\big\}.
\]
All 46,295 intersections are empty. At 43 rows either label could have degree greater than 21, which explains the need to select six neighbours in the general test.

\paragraph{Finite checks.}
The supplement \cite{supp} contains the catalogue, a generator and a separately implemented checker. The checker regenerates the small pair coverings by column supports, joins sorted row lists and matches completed designs to the catalogue. To find bijections it restricts the rows to successively longer prefixes of mapped points and compares their multisets. Every genuine bijection passes each restriction, and equality at full depth is exact. Point invariants only exclude unequal signatures. The overlap index in the last search uses a hash followed by full comparison. A collision can add work but cannot remove a match. A second program chooses a centre maximizing the number of pairs of multiplicity at least ten among seven selected points and also excludes 43 rows. The exhaustive classification and coverage of all labelled choices rely on finite integer computations. Separate Lean checks cover the two displayed examples. They do not establish exhaustiveness.

\paragraph{AI assistance.}
OpenAI ChatGPT and Codex generated the mathematical arguments, programs, computational checks and manuscript drafts under the author's direction.

\end{document}